\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[margin=1.07in,top=1.06in,bottom=1.02in,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,enumitem}
\usepackage{xcolor,fancyhdr,needspace}
\definecolor{ink}{HTML}{183444}
\definecolor{accent}{HTML}{11675F}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,
  pdftitle={Gold partitions and balanced comparisons in partially ordered sets of width three},
  pdfauthor={Christopher D. Long},pdfsubject={Combinatorics of partially ordered sets}]{hyperref}
\usepackage{bookmark}
\setlist{leftmargin=*,itemsep=2pt,topsep=5pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\PP}{\mathbb{P}}
\newcommand{\EE}{\mathbb{E}}
\newcommand{\bef}{\mathrel{\prec}}
\newcommand{\ds}{\downarrow}

\allowdisplaybreaks[1]
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink}Gold partitions and balanced comparisons\\[4pt]
in partially ordered sets of width three\par}
\vspace{10pt}
{\large Christopher D. Long}\par
\smallskip
{\small\href{https://orcid.org/0009-0002-7614-381X}{ORCID 0009-0002-7614-381X}
\quad$\cdot$\quad 8 December 2026}
\end{center}
\begin{abstract}
We give a computer-assisted proof of Peczarski's gold partition conjecture
for every finite nonchain of width at most three. Two comparisons can be
fixed in advance so that, on every consistent path, the numbers of linear
extensions left after one and two answers sum to at most the original
number. The first comparison is therefore balanced between one third and
two thirds. A separate argument classifies equality. The nonchains in
this width range whose balance constant is exactly one third are the
ordinal sums of singletons and three-point orders with one relation,
with at least one such three-point summand. In particular every poset
of width exactly three admits a strictly balanced pair. The proofs
bound the position of a pivot in the majority order, then reduce
the remaining possibilities to finite trees of prefix counts and
polynomial inequalities. We supply integer certificates and exact
verification programs.
\end{abstract}

\noindent{\small\textit{2020 Mathematics Subject Classification.}
Primary 06A07. Secondary 05A20, 68P10.\par}
\noindent{\small\textit{Keywords.} Linear extensions, comparison sorting, balance constant, gold partition.\par}

\section{Introduction}\label{intro}
Suppose that the possible outcomes of a sort are the linear extensions
of a finite partially ordered set \(P\). A question about two elements
partitions these outcomes into two classes. A large smaller class
guarantees progress even when the answer leaves the larger class.

Write \(e(P)\) for the number of linear extensions. Give each extension
probability \(1/e(P)\), and let \(p(x,y)=\PP(x\bef y)\) be the probability
that \(x\) comes before \(y\). The \emph{balance constant} is
\[
 \delta(P)=\max_{x\ne y}\min\{p(x,y),p(y,x)\},
\]
with the empty maximum taken as zero. The width is the largest
cardinality of an antichain. The \(1/3\)--\(2/3\) conjecture asks whether
\(\delta(P)\ge 1/3\) for every finite nonchain
\cite{Kislitsyn1968,Fredman1976,Linial1984,Sah2021}.

\subsection{Two questions fixed in advance}
Choose two comparisons and let \(t_i\) count the extensions compatible
with the first \(i\) answers. Thus \(t_0=e(P)\). A \emph{gold partition}
requires \(t_1+t_2\le t_0\) for every consistent answer sequence
\cite{Peczarski2006,Peczarski2017}. The second comparison is the same
on both branches. If its answer is forced, \(t_2=t_1\).

The smallest sharp example is the order \(E\) on \(b,a,x\) with just
\(b<x\). Its extensions are \(abx,bax,bxa\). Compare \(b\) with \(a\),
then \(a\) with \(x\). The first answer either identifies \(abx\) or
leaves two words that the second question separates. The worst path
has \(t_1+t_2=2+1=3\), and \(\delta(E)=1/3\).

Theorem~\ref{g:main} gives a gold partition for every finite nonchain
of width at most three, without any bound on its size.
Corollary~\ref{g:balance} gives the ordinary balance bound. In fact the gold
condition gives the stronger sorting bound of Peczarski
\cite[Propositions~2--3]{Peczarski2006}, also discussed
in~\cite[\S1.3]{Gupta2026}.

\begin{corollary}\label{sort}
Every poset of width at most three can be sorted in at most
\(\lfloor\log_\varphi e(P)\rfloor\) comparisons, where
\(\varphi=(1+\sqrt5)/2\).
\end{corollary}
\begin{proof}
While more than one extension remains, ask the first gold question.
If \(t_1\le t_0/\varphi\), start a new round. Otherwise ask the
second question. Then
\(t_2\le t_0-t_1<t_0(1-1/\varphi)=t_0/\varphi^2\).
Each new relation preserves the width bound, so the process can
continue. After \(k\) comparisons at a round boundary there remain
at most \(e(P)/\varphi^k\) extensions and at least one. The bound
follows. It concerns only the questions asked, irrespective of the
cost of finding them.
\end{proof}

Theorem~\ref{d:main} gives a second proof of ordinary balance. The
direct argument retains enough information at equality to prove
Theorem~\ref{e:main}. In particular \(\delta(P)>1/3\) for each poset
of width exactly three. This strict inequality leaves open whether
one positive improvement works simultaneously for all those posets.

\subsection{Relation to earlier work}
Linial~\cite{Linial1984} proved the balance bound for width two.
Aigner~\cite{Aigner1985} classified equality in that case, and
Sah~\cite{Sah2021} obtained a uniform improvement for the other
width-two orders. For general finite nonchains, the bound
\((5-\sqrt5)/10\) of Brightwell, Felsner and Trotter~\cite{BFT1995}
has been improved by a positive absolute amount in the preprint
of Aires, Chan, Pak and Panova~\cite{ACPP2026}. See
Peczarski~\cite{Peczarski2019} for the question of a gap above
one third.

Peczarski introduced gold partitions and treated, among other classes,
6-thin orders~\cite{Peczarski2006,Peczarski2008}. Gupta's census
\cite[Theorem~5]{Gupta2026} verifies gold through fourteen elements.
Fathi~\cite[\S1, Corollary~7.38 and Theorem~25.8]{Fathi2026} gives a two-event formulation, proves gold
when there are no two disjoint three-element antichains, and proves
ordinary balance at width three when every point is incomparable
with at most ten others. Three disjoint six-point chains illustrate
the distinction between these hypotheses and a width bound alone.
Each point has twelve incomparable partners and there are six
disjoint three-element antichains.

The closest antecedent to the method here is the later part of
Fathi's version~23~\cite[\S\S29--31]{Fathi2026}. He conditions on
the first exit from an ideal, proves a uniform improvement for width
three with three minima or three maxima, and reduces a possible
counterexample to ordinary balance, after removing forced endpoints,
to two possible second layers. We use the same exit probabilities.
The additional steps here include the delay estimate of
Lemma~\ref{g:cutoff} under failure of gold, bounds obtained by waiting
for missing predecessors, and finite searches excluding all remaining
branches, including the additional equality cases for ordinary balance.

Recent preprints also study
two-arm branches~\cite{Malek2026} and quantitative bounds at
width three~\cite{Eriksson2026}. Our arguments do not rely on
these recent claims.

\subsection{Proof strategy and scope}
In each argument a hypothetical obstruction orders the points by
majority preference. An initial segment of this order is an ideal.
Removing it leaves at most three minimal points, so we can describe
the next possibilities by a short list. Width alone does not bound
how long a point can wait on the list. The essential reductions
control this delay by conditioning on the set of an initial segment
of a random extension.

Section~\ref{g:section} uses correlation inequalities and a moment
estimate to restrict the possible positions of several points. It then
uses joint minority events to exclude every remaining case.
Section~\ref{d:direct} uses insertion counts instead and works with
weak probability inequalities. Section~\ref{e:equality} analyzes the
extra cases allowed by equality. The two arguments share a deletion
inequality and some counting methods, but the direct proof uses no
gold certificate. Section~\ref{verification} describes the exact checks
and their limitations. Neither proof settles the respective conjecture
at arbitrary width.

\section{Gold partitions through width three}\label{g:section}

\begin{theorem}\label{g:main}
Let \(P\) be a finite nonchain of width at most three. Two comparisons
can be chosen in advance so that every consistent sequence of answers
satisfies
\[
                   t_1+t_2\le t_0,
\]
where \(t_i\) counts the linear extensions consistent with the first
\(i\) answers.
\end{theorem}

This is the width-three case of Peczarski's gold partition
conjecture~\cite{Peczarski2006}. We allow a forced second answer,
which leaves the count unchanged~\cite[pp.~106--107]{Peczarski2017}. In particular a comparison giving an
exact half split suffices, even if it must be repeated.
See also Gupta~\cite{Gupta2026} and the two-event formulation of
Fathi~\cite[\S1, equation~(2) and Lemma~1.3]{Fathi2026}.

\begin{corollary}\label{g:balance}
Every finite nonchain of width at most three has a pair for which each
relative order occurs in at least one third of its linear extensions.
\end{corollary}
\begin{proof}
On the larger first branch, choose the more frequent second answer.
Then \(t_2\ge t_1/2\), so \(3t_1/2\le t_0\).
\end{proof}

We prove Theorem~\ref{g:main} by contradiction. First, a correlation
argument bounds the number of points that can precede a designated
point in majority order. This leaves three possible beginnings. We
extend them only when the information already exposed fails to yield
a contradiction. The two finite tests used at the leaves are a count
of possible insertion slots and a polynomial inequality in the
probabilities of leaving a marked set. The proof uses its own
certificates throughout.

\subsection{The majority order under failure}\label{g:majority}

Let \(e(Q)\) denote the number of linear extensions of the induced
order on a set \(Q\), with \(e(\varnothing)=1\). Write \(s<t\) for
a relation of the poset and \(s\bef t\) for precedence in a uniform
random linear extension. Put \(D(t)=\{s:s<t\}\). An ideal contains
the predecessors of each of its elements, and a filter is the dual
notion.

Suppose a counterexample exists. No pair ties. Orient each pair in
its more likely direction and call the opposite event its minority
event. For any two such events \(A,B\), including repetitions, we have
\begin{equation}\label{g:failure}
                  \PP(A)+\PP(A\cup B)<1 .
\end{equation}
Indeed, ask first the comparison with larger minority probability
\(m\). Its smaller branch works with any second comparison since
\(2m<1\). On its larger branch the outcome realizing the other
minority has mass at most \(m\), measured in the original space.
Failure therefore requires \(\PP(A^c\cap B^c)>m\), proving
\eqref{g:failure} in either order.

In a directed triangle every extension violates at least one edge.
Take a largest minority event \(A\) of probability \(m\ge 1/3\)
and denote the others by \(B,C\). The disjoint events
\(A^c\cap B^c\) and \(A^c\cap C^c\) both have probability greater
than \(m\), yet together have probability at most \(1-m\).
This contradiction excludes directed triangles. The orientation
is consequently transitive and defines a linear extension, the
\emph{majority order}.

For \(p=\PP(A)\), \(s=1-p\) and \(K=\max\{1/2,p/s\}\), we obtain
\begin{equation}\label{g:conditional}
                     \PP(B^c\mid A^c)>K .
\end{equation}
The common majority mass exceeds \(p\) and also exceeds \(\PP(B)\),
hence exceeds \(\PP(B\setminus A)\). This proves both bounds, also
when a comparison is forced.

\subsection{Correlation and deletion}\label{g:correlation}

The order polytope of \(Q\) consists of times in \([0,1]^Q\) increasing
weakly along all relations. Its volume is
\(V(Q)=e(Q)/|Q|!\) by partition into ordering simplices
\cite[Corollary~4.2]{Stanley1986}. Under uniform measure the induced extension is
uniform and independent of the sorted values.

We use positive association on a bounded full-dimensional polytope
closed under coordinatewise minimum and maximum. Uniform measure there
satisfies \(\EE(fg)\ge\EE(f)\EE(g)\) for the bounded increasing
functions used below. Indeed on a finite product grid the indicator
of the region is log-supermodular by the two closure properties.
Apply the finite FKG inequality~\cite{FKG1971} and take Riemann
limits on successively finer grids. The boundaries and the
discontinuities of our integrands have measure zero. Negating one
function reverses the inequality for opposite monotonicities.

\begin{lemma}[Common pivot]\label{g:common}
For a point \(w\) and points \(u_i\ne w\),
\[
       \PP\Bigl(\bigcap_i\{w\bef u_i\}\Bigr)
                       \ge \prod_i\PP(w\bef u_i).
\]
The same statement holds after imposing any consistent set of
additional order relations.
\end{lemma}
\begin{proof}
For this form of Shepp's XYZ inequality~\cite{Shepp1982}, set
\(r=-t_w\) and \(v_i=t_i-t_w\) for \(i\ne w\), with \(v_w=0\).
The transformed region has constraints
\(-1\le r\le 0\), \(r\le v_i\le r+1\) and the order inequalities
on the \(v_i\). These difference constraints are preserved by both
coordinatewise operations. The absolute Jacobian is one. The
events \(v_{u_i}>0\) are increasing, so repeated association proves
the claim. Conditioning on new relations gives the uniform law of
the enlarged order.
\end{proof}

\begin{lemma}[Filter inequality]\label{g:fish}
For filters \(U,W\) of the same poset,
\[
        V(U\cup W)V(U\cap W)\ \ge\ V(U)V(W).
\]
The same inequality holds for ideals, and in either case it also
holds with \(e\) in place of \(V\).
\end{lemma}
\begin{proof}
Here is the volume argument for the Fishburn inequality
\cite{Fishburn1984,Virtanen2026}. Given times on \(U\cap W\), there are no
relations between the two differences. Their available volumes are
increasing functions of the intersection times since all constraints
from the intersection give upper bounds on times in the differences.
Under uniform measure on the intersection polytope the expectations
of these functions are \(V(U)/V(U\cap W)\) and \(V(W)/V(U\cap W)\).
The expectation of their product is \(V(U\cup W)/V(U\cap W)\).
Association proves the assertion, including the empty intersection
by the convention \(V(\varnothing)=1\). Duality gives the ideal case.
For counts use
\(|U\cup W|!\,|U\cap W|!\ge |U|!\,|W|!\).
\end{proof}

For distinct minima \(u,v\) of an \(n\)-point order \(Q\), the filters
\(Q-u,Q-v\) give
\begin{equation}\label{g:delete}
 e(Q)e(Q-\{u,v\})\ \ge\ \frac{n}{n-1}e(Q-u)e(Q-v).
\end{equation}
Thus deleting \(v\) multiplies the probability that \(u\) comes
first by at least \(n/(n-1)\). The dual holds for maxima and last
probabilities.

\subsection{A bound on delay in the majority order}\label{g:delay}

Fix a pivot \(w\). Let \(S\) comprise the points earlier in majority
order and let \(T\) comprise the later points incomparable with \(w\).
For \(g\in S\setminus D(w)\) put
\[
 \begin{aligned}
 H&=\PP(w\text{ precedes all of }T),&
 G_g&=\PP(g\bef w,\ w\text{ precedes all of }T),\\
 p&=\PP(w\bef g),&s&=1-p.
 \end{aligned}
\]
The \(m=|\min T|\) minima of \(T\) form an antichain with \(w\), so
\(m\le2\). Conditional on \(g\bef w\), apply
\eqref{g:conditional} to each of these minima and then
Lemma~\ref{g:common}. If \(m>0\) this gives \(G_g>sK^m\).
If \(m=0\) then \(G_g=s\) and \(K<1\). In all cases
\begin{equation}\label{g:hitting}
 G_g>sK^2,\qquad G_g>\max\{s/4,p/2,1/6\},\qquad G_g>H/3 .
\end{equation}
Indeed \(K^2\ge p/(2s)\), and either \(s\ge2/3\) or \(p\ge1/3\).
For the last inequality use \(H-G_g\le p<2G_g\). If \(m\le1\)
we also have \(G_g>\max\{s/2,p,1/3\}\).

\begin{lemma}[Delay bound]\label{g:cutoff}
Suppose \(S=B\mathbin{\dot\cup}J\mathbin{\dot\cup}R\), where \(B\)
is an ideal, \(J\subseteq D(w)\) has size \(d\in\{0,1\}\), and
\(R\ne\varnothing\) consists of points incomparable with \(w\) and
above every point of \(B\). For \(x\) maximal in \(R\) write
\(\beta=|R|\PP_R(x\text{ last})\). Then
\begin{equation}\label{g:cutoffeq}
 \frac{G_x}{H}\le\frac{d+1}{\beta+d+1},
 \qquad \beta<2(d+1),\qquad |R|<4(d+1).
\end{equation}
\end{lemma}
\begin{proof}
For each ideal \(I\) of \(R\) containing \(x\), put \(j=|I|\).
Under its uniform order-polytope law the time \(T_x\) satisfies
\begin{equation}\label{g:moment}
                 \EE_I T_x^k\ge\frac{\beta}{\beta+k}
                 \qquad(k=1,2,\ldots).
\end{equation}
Delete maxima outside \(I\) successively. The dual of
\eqref{g:delete} implies \(\PP_I(x\text{ last})\ge\beta/j\).
The largest time has \(k\)-th moment \(j/(j+k)\). Given its label
and value, the remaining times scaled by this value are uniform on
the smaller polytope. If \(x\) is necessarily last, use \(j\ge\beta\).
Otherwise induction on \(j\), separating the case where \(x\) is
last, gives the lower bound
\[
 \frac{j}{j+k}\left[\frac{\beta}{j}
     +\left(1-\frac{\beta}{j}\right)\frac{\beta}{\beta+k}\right]
                       =\frac{\beta}{\beta+k}.
\]

Stop a random extension immediately before the first letter outside
\(S\cup\{w\}\), or at the end. The prefix contains \(w\) precisely
on the event counted by \(H\), since no successor can precede \(w\).
Given its set, all legal prefix orders have the same continuations
satisfying this stopping rule. Condition on such a set containing
\(w\). If \(x\) is missing it contributes nothing to \(G_x\).
Otherwise \(B\) and \(J\) are present. Condition further on the
exact word through the last letter of \(B\), using the empty word
when \(B=\varnothing\). No element of \(R\) has appeared. If \(w\)
has already appeared then \(x\bef w\) fails. Otherwise the remaining
prefix is uniform on an ideal \(I\) of \(R\) containing \(x\),
together with \(w\) and \(d'\le d\) remaining members of \(J\).

Write \(u\) for the time of \(w\) and \(t\) for the times on \(I\).
No point of \(R\) can be below a predecessor of \(w\). Integrating
out the remaining member of \(J\), if present, gives density
proportional to \(u^{d'}f(u,t)\) relative to independent uniform \(u\)
and uniform order-polytope times on \(I\). For \(d'=0\) we have
\(f=1\). For \(d'=1\) substitute \(ur\) for the predecessor time.
Then \(f\) is the length of the set of \(r\in[0,1]\) satisfying
\(ur\le t_i\) for every successor \(i\) of that predecessor in \(I\).
It decreases weakly in \(u\) and increases weakly in \(t\).

For fixed \(t\), weighting the density proportional to \(u^{d'}\) by
the decreasing function \(f\) makes the chance of \(u>t_x\) at most
\(1-t_x^{d'+1}\). The marginal weight
\(\int_0^1 u^{d'}f(u,t)\,du\) is increasing in \(t\). Association
therefore bounds the weighted mean of this decreasing upper bound by
its unweighted mean. By \eqref{g:moment} this is at most
\((d'+1)/(\beta+d'+1)\), which increases with \(d'\).
Averaging proves the weak inequality in \eqref{g:cutoffeq}.
Now \(G_x/H>1/3\) by \eqref{g:hitting}, giving the strict bound
on \(\beta\). There are at most two maxima of \(R\) since all are
incomparable with \(w\). Their \(\beta\)'s sum to \(|R|\).
\end{proof}

\subsection{Three beginnings and their continuations}\label{g:beginnings}

Remove successive unique minima. They form a forced prefix, so the
remaining order is still a nonchain and any gold comparison scheme
there would work in the original order. Take the last minimum \(a\)
in majority order as pivot. In Lemma~\ref{g:cutoff} we can use
\(B=J=\varnothing\) and \(R=S\). Thus \(1\le |S|\le3\), and each
maximal rate \(\beta\) is less than two. A greatest element is
impossible for \(|S|\ge2\). For \(|S|=3\) there are at most two
maxima, and a chain of two together with an isolated point has
rate two at the chain top. Only one bottom below two maxima remains.
Hence the two longer possible initial segments are
\begin{enumerate}
 \item \(b,x,a\), with three minima,
 \item \(b,x,y,a\), with minima \(b,a\) and \(D(x)=D(y)=\{b\}\).
\end{enumerate}

If \(|S|=1\), the order starts \(b,a\), with just these minima.
The available letters after \(b\) are \(a\) and at most two points
having \(b\) as sole predecessor. For an initial word \(v\) write
\([v]\) for its probability. Swapping the two minima gives
\([ba]=[ab]\le[a]\), and \([a]=\PP(a\bef b)<1/2\).
If there were no other choice then \([b]=[ba]\le[a]\).
With just one other choice \(x\), we would have
\(1=[a]+[ba]+[bx]\le 2[a]+\PP(x\bef a)\).
But \(a\bef b\) and \(x\bef a\) are disjoint minority events, in
contradiction to \eqref{g:failure}. Thus the third beginning is
\begin{enumerate}
 \setcounter{enumi}{2}
 \item \(b,a\), with \(D(x)=D(y)=\{b\}\) and \(x\) earlier than
 \(y\) in majority order. Other letters may intervene before \(x\)
 or between \(x\) and \(y\).
\end{enumerate}

A state records an exact initial segment \(L\) of the majority
order and the \emph{frontier} \(C=\min(P\setminus L)\) listed in
relative majority order. We identify a word with its underlying set
when taking set operations. The \emph{marked ideal} \(M=L\cup C\)
records the full predecessor set of each of its letters. Every
exterior point lies above a letter of \(C\). Only the first letter
of \(C\) is guaranteed to come next.

An advance transfers the first letter \(g\) of \(C\) to \(L\).
Retain the other frontier letters and add as many new minima as
permitted, including the possibility of none, up to frontier size
three. Each new letter has as predecessors an ideal of the enlarged
\(L\) containing \(g\), since it has just become minimal. Take all
such choices independently, label new letters in relative majority
order and interleave the two lists in all order-preserving ways.
This includes every actual continuation. Extra states cannot
invalidate an exclusion.

For the two longer beginnings start with
\((L,C)=(\varnothing,bxa)\) and \((b,xya)\), respectively.
Advance twice, keeping only states whose concatenation \(LC\)
starts with the specified beginning at each step. This gives
twelve states each. In the third case start with \((b,axy)\).
A finite tree specifies which states to advance. Both verifiers
require every child at each advance. Only the exposed majority
segment has bounded length, and no bound on \(|P|\) is assumed.

\Needspace{16\baselineskip}
\subsection{Excluding delayed pivots by counting slots}\label{g:census}

Some states in the third tree can be excluded by enumerating the
entire earlier set \(S\) of a delayed pivot. Encode \(S\) in majority
order by a word of predecessor masks. The first position has bit index
zero. In the following table, a string in a set column denotes the
set of its letters. In all rows \(D(x)=D(y)=\{b\}\).
\begin{center}
\small
\begin{tabular}{@{}clcccrr@{}}
\toprule
Test & Start of \(S\) & Pivot and predecessors & \(B\) & \(J\)
 & \(\max |S|\) & Survivors\\
\midrule
Y & \(bax\)   & \(D(y)=b\)   & \(\varnothing\) & \(b\) & 8 & 4\\
W & \(baxyt\) & \(D(w)=a\)   & \(\varnothing\) & \(a\) & 8 & 4\\
W & \(baxyt\) & \(D(w)=ba\)  & \(b\)           & \(a\) & 9 & 5\\
Z & \(baxyw\) & \(D(z)=by\)  & \(bax\)         & \(y\) & 11 & 51\\
Z & \(baxyw\) & \(D(z)=bay\) & \(bax\)         & \(y\) & 11 & 95\\
\bottomrule
\end{tabular}
\end{center}
In W, \(D(t)=bax\). In Z, \(D(w)=D(t)=bax\) and \(w\) comes
before \(t\) in majority order. For W with \(D(w)=ba\), the
three minima \(x,y,w\) after \(ba\) exhaust all choices, so every
remaining point lies above \(b\). For Z the three minima after
\(baxy\) are \(w,t,z\). Every subsequent point earlier than \(z\)
is \(w\) or \(t\) or above one of them, hence above \(bax\).
Consequently \(R=S\setminus(B\cup J)\) in every row satisfies
Lemma~\ref{g:cutoff}, giving \(|R|\le7\). In Z, \(B\) may include
points incomparable with \(z\). The lemma conditions on consuming
\(B\) and does not require \(B\subseteq D(z)\).

Start with masks \((0,0,1)\) for Y and \((0,0,1,1,7)\) otherwise.
Append each nonempty ideal of the preceding word containing \(B\)
as the next mask. It must be nonempty since only \(a,b\) are minimal.
Among earlier points incomparable with the pivot and outside this
mask, every two must be comparable. Otherwise they form a
four-element antichain with the new letter and the pivot. Impose
this necessary test, allowing extra words, in particular by omitting
further position restrictions on \(t\) in Z.

\paragraph{A common distribution of slots.}
Write \(v\) for the pivot and \(D=D(v)\).
For each ideal \(I\) of \(S\) containing \(D\), consider the stopped
set \(I\cup\{v\}\) of Lemma~\ref{g:cutoff}. For every maximal
\(g\) of \(S\) outside \(D\) define
\[
 N_I=\sum_{D\subseteq J'\subseteq I} e(J')e(I\setminus J'),
 \qquad
 N_{Ig}=\sum_{\substack{D\subseteq J'\subseteq I\\g\in J'}}
                     e(J')e(I\setminus J'),
\]
summing over ideals \(J'\) of \(S\). These count orders by the
letters preceding \(v\). Given a stopped set of positive probability
the chance of \(g\bef v\) is \(N_{Ig}/N_I\).
By \eqref{g:hitting} a single distribution of stopped sets given
the event of mass \(H\) must give every coordinate mean greater
than \(1/3\). Equivalently, a necessary test is that the convex
hull of
\[
                     (3N_{Ig}-N_I)_g
\]
meet the strictly positive orthant. Indeed positive rescaling of
individual vectors preserves this test by reweighting and normalizing.
Including stopped sets that never occur only relaxes the test.
A vector missing every qualifying maximum is strictly negative in
each coordinate and can be discarded.

There are one or two coordinates. In dimension one a positive
entry suffices. In dimension two a single vector may work.
Otherwise a segment between \((x,y)\) and \((z,t)\), with
\(x,t>0\) and \(y,z\le0\), meets the open positive quadrant
exactly when \(xt>yz\), by solving the two linear inequalities
in the mixing weight. A segment suffices since a ray from zero
through a feasible point reaches a vertex or an edge on the outer
boundary of the convex hull. For a lower-dimensional hull use the
segment or singleton itself.

Apply this test at every size through the bound, extending words
even after they fail. The Y tails after the starting word are
empty, \((2)\), \((2,10)\) or \((3)\). The W tails are empty,
\((9)\), \((11)\) or \((13)\), with \((9,41)\) also possible
when \(D(w)=ba\). The two Z lists are generated at verification
time. The independent replay counts orders by deleting the last
letter, with and without the added relation \(g<v\). It tests
infeasibility by a separating normal
\((\lambda,1-\lambda)\), \(0\le\lambda\le1\), taking the
intersection of the closed intervals where each scalar product
is nonpositive. This is equivalent by separation of the compact
convex hull from the open positive quadrant. Both computations
give the same five survivor sets.

\paragraph{Matching a state.}
An exclusion is valid only if no surviving word can represent the
earlier points. Keep the known initial segment before the pivot
fixed and try all increasing placements of earlier frontier
letters, requiring their exact recorded predecessor sets.
Each unmarked position must be above a placed frontier letter.
If the pivot is in \(L\) or first in \(C\), the earlier set is
exact. These are necessary conditions on every actual occurrence.
The replay uses these placements for all rows. The first verifier
uses the short lists for Y and W directly and tries all placements
for Z. For example the second letter of the two-letter W tail
requires the first as a predecessor, so it cannot be marked
without the first.

\subsection{Polynomial inequalities for the remaining leaves}\label{g:poly}

\paragraph{Exit probabilities.}
We use the common suffix probabilities of
Fathi~\cite[Lemma~30.1]{Fathi2026}, writing each exit mass per
ordering of the prefix.
For each ideal \(I\) of \(M\), let \(F_I=e(P\setminus I)/e(P)\)
be the probability of one specified legal order of \(I\) as the
initial word. Write \(I+j=I\cup\{j\}\), \(A_I=\min(M\setminus I)\)
and put
\[
                   E_I=F_I-\sum_{j\in A_I}F_{I+j}.
\]
Thus \(E_I\ge0\) is the probability per fixed word of leaving \(M\)
immediately after it, counting termination as an exit.
In particular \(E_M=F_M>0\). If \(I\cap C=\varnothing\), no
exterior letter is available. Also if some ideal \(J\supseteq I\)
of \(M\) has three available marked choices, any exterior letter
available after \(I\) would remain available after \(J\), violating
width. Set \(E_I=0\) in these two cases. Call all other ideals
active. The recursion expresses each \(F_I\) as an integer linear
form in active \(E\)'s, with
\(F_\varnothing=\sum_I e(I)E_I=1\).

Lemma~\ref{g:fish} on complementary filters gives
\begin{equation}\label{g:quadratic}
           F_{I\cap J}F_{I\cup J}-F_IF_J\ge0 .
\end{equation}
For \(j\in A_I\) we also have
\begin{equation}\label{g:aggregate}
                 F_IE_{I+j}-F_{I+j}E_I\ge0 .
\end{equation}
Indeed the probability of each currently available exterior point
coming first cannot decrease upon deleting \(j\), by
\eqref{g:delete}. Sum over these points and allow for new exterior
choices or termination.

\paragraph{Witnesses and waiting.}
For incomparable marked letters \(s,t\), with \(s\) earlier in
majority order, the edge \((s,t)\) denotes the minority event
\(t\bef s\). A word witnesses it when \(t\) occurs before \(s\),
including the case that \(t\) is present and \(s\) absent.
For a list \(\mathcal K\) of events, let \(v_I(\mathcal K)\) count
the orders of \(I\) witnessing none. Compute this count recursively
by removing a maximal last letter, disallowing removal of \(t\)
when a corresponding \(s\) is absent. The empty word has count one.
The probability already witnessing at least one listed event at
exit is
\[
         Q(\mathcal K)=\sum_I\bigl(e(I)-v_I(\mathcal K)\bigr)E_I.
\]
For each ordered pair \(A,B\) of minority events including repetitions,
\eqref{g:failure} gives a strict linear inequality
\begin{equation}\label{g:row}
              R_{AB}=F_\varnothing-Q(A)-Q(A,B)>0 .
\end{equation}

Select one event \(Z=(t\bef s)\) and let \(Z'\) denote the other.
Retain active \(I\) with both letters absent and
\(D(t)\subseteq I\cup D(s)\). On these sets put
\[
         m_I=\mathbf{1}_{\{Z=A\}}e(I)+v_I(Z')
\]
and set \(m_I=0\) elsewhere. If any weight is positive put
\(J_0=D(s)\cup\bigcap_{m_I>0}I\). This ideal omits \(s,t\) and
contains \(D(t)\). We claim
\begin{equation}\label{g:waiting}
           R_{AB}F_{J_0}-F_{J_0+t}\sum_I m_IE_I\ge0 .
\end{equation}

To see this, reveal the first exterior letter following a retained
exit word and then wait until all predecessors of \(s\) have
appeared. The exterior letter exists since \(s,t\) are missing.
Stop immediately after that letter if the predecessors were already
present. At this stopping time \(s\) has not appeared. If \(t\)
has appeared then \(t\bef s\) holds. Otherwise the consumed set
contains \(J_0\) and omits both \(s,t\). Conditional on this history
the suffix is uniform since stopping is determined by the prefix.
The point \(t\) was available after \(J_0\). Deleting the additional
consumed letters in a legal order can only increase its first
probability by \eqref{g:delete}. Thus \(F_{J_0+t}/F_{J_0}\) bounds
the probability of success from below for every retained word.

When \(Z=A\), success supplies one missing count for \(A\).
If \(Z'\) was unwitnessed it also supplies a missing count for
the union. When \(A=B\) both counts are needed. Summing the
missing contributions gives \eqref{g:waiting} by
\eqref{g:failure}. Each choice of \(Z\) yields a separate
inequality. Adding two estimates for the same missing union mass
would be unjustified.

\paragraph{Additional strict inequalities for the third beginning.}
For a pivot \(w\) in \(L\) or first in \(C\), the earlier set \(S\)
is completely known. For \(g\in S\setminus D(w)\) we have
\[
            G_g=\sum_{\substack{I\subseteq S,\ g\in I\\
                               D(w)\subseteq I}}e(I)F_{I+w}
\]
over ideals \(I\), by specifying precisely the set before \(w\).
On this event no exterior letter can precede \(w\). Every minimum
of \(P\setminus S\) is marked since each exterior letter lies above
a member of \(C\) outside \(S\). Hence \(m=|A_S|-1\).

Use \(6G_g>1\), \(4G_g>s\), \(2G_g>p\) from \eqref{g:hitting}.
For \(v=1/2,2/3,3/4,1\) use also
\[
          G_g>\frac{p^2}{1-p}\ge(2v+v^2)p-v^2 ,
\]
by expanding \((p-v(1-p))^2\). When \(m\le1\) add
\(3G_g>1\), \(2G_g>s\), \(G_g>p\). In these linear rows replace
\(p,s\) on the right by their respective witnessed lower bounds
for \(w\bef g\) and \(g\bef w\), and replace one by \(F_\varnothing\).
Clear each tangent denominator by the square of the reduced
denominator of \(v\). The resulting differences are strictly positive.

\subsection{Reading and checking the gold certificates}\label{g:verify}

At each polynomial leaf, a certificate lists pairs of a zero-based
row index and a nonnegative integer multiplier. The rows consist of
the quadratic inequalities above, followed by the products of each
strict linear row with each active \(E_I\). Collect like monomials
in the weighted sum. The verifier requires all coefficients to be
nonpositive and at least one of the following conditions to hold.
\begin{enumerate}
 \item The coefficient of \(E_M^2\) is negative.
 \item A product of a strict linear row with \(E_M\) receives a
 positive multiplier.
\end{enumerate}
Since \(E_M>0\), the first condition makes the sum negative despite
its nonnegative summands. The second makes it positive despite
its nonpositive coefficients. Either condition excludes the state.

\paragraph{Index conventions.}
The following details allow the row numbers to be reconstructed.
In the first longer beginning the initial insertion order of the
labels is \(b,x,a\), and in the other two it is \(b,a,x,y\).
Append new letters in order from the unused part of
\(w,t,z,j,k,l,m,n,p,q,r,s\).
At an advance try increasing numbers of new letters. For their
predecessor ideals enumerate binary membership strings on the old
\(L\) lexicographically, append \(g\), and discard nonideals.
Take ordered tuples of these choices lexicographically, then all
merges, preferring a retained letter to a new letter at each step.

\begin{enumerate}
 \item List ideals at first visit in a depth-first traversal from
 the empty set adding available letters in label insertion order.
 Restrict this list to the active ideals for the variable order.
 List incomparable pairs by increasing position pairs in \(LC\)
 in lexicographic order.
 \item Traverse ordered pairs of these edges in list order, outer
 index first. Append \eqref{g:row} to the linear list. Append
 \eqref{g:waiting}, when defined, to the quadratic list for
 \(Z=A\) and then \(Z=B\), omitting the repetition if \(A=B\).
 In the third beginning append the additional linear rows in the
 displayed order for successive pivots, and within each pivot
 for \(g\) in alphabetical order.
 \item Append \eqref{g:quadratic} for each unordered inclusion-incomparable
 pair of ideals in lexicographic index order. Then for each \(I\)
 append the same inequality for \(I+j,I+k\) for all unordered
 pairs of available letters in insertion order, even if redundant.
 When \(I\) is active append \eqref{g:aggregate} for each available
 \(j\). Finally append the products in linear-row order with active
 ideal as the inner index.
\end{enumerate}

\paragraph{A one-row example.}
The first longer-start certificate has \(L=bx\), \(C=a\) and
\(M=\{b,x,a\}\) an antichain. The active sets are \(M,ba,xa,a\).
For \(A=\{x\bef b\}\) and \(B=\{a\bef x\}\), counting words
gives \(R_{AB}=-2E_M-2E_{xa}\), contradicting
\eqref{g:row}. In the file there are 22 quadratic rows before
the products. The linear row has index 2 and \(E_M\) index 0,
so the single entry \((30,1000)\) certifies the contradiction
by multiplying this row by \(1000E_M\).

\paragraph{Finite computation and conclusion.}
The files in \texttt{related/gold/} contain
\texttt{gold\_weights.json} for the longer beginnings and
\texttt{fork\_weights.json} for the third. The latter is a
one-root tree. An \texttt{advance} entry lists all children in
the prescribed order, a letter Y, W or Z denotes a census exclusion,
and a list of index--multiplier pairs denotes a polynomial leaf.
The two implementations \texttt{check.py} (with \texttt{census.py})
and \texttt{replay.py} use the same certificates. The former uses
recurrences on ideals and collected coefficients, the latter explicit
marked words and an ordered coefficient matrix, combining symmetric
entries at the final test. All verification arithmetic is integral
and needs no numerical optimizer.

\begin{center}
\small
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Beginning & Advances in tree & Polynomial leaves & Y & W & Z\\
\midrule
Two longer starts & \multicolumn{1}{c}{---} & 24 & 0 & 0 & 0\\
Two-minimum fork & 66 & 417 & 34 & 68 & 81\\
\bottomrule
\end{tabular}
\end{center}
Both implementations pass all cases. Of the 441 polynomial leaves,
267 use the strict product alone and 174 also have a negative
\(E_M^2\) coefficient. The 183 census exclusions exhaust the other
leaves. Every counterexample must enter one of the three beginnings
and follow some child at each advance. Since the finite trees
exclude every leaf, this proves Theorem~\ref{g:main}.
\hfill\(\square\)

\section{A direct argument for balance}\label{d:direct}

\begin{theorem}\label{d:main}
Every finite nonchain of width at most three has a pair whose two orders
each occur in at least one third of its linear extensions.
\end{theorem}

We give a second proof of Corollary~\ref{g:balance}, using different
certificates from the gold argument.
It also identifies the cases in which one third is sharp.
Throughout this section, suppose that \(P\) has width at most three and
\(\delta(P)\le 1/3\). We work with this weak inequality throughout the
reductions, reserving a strict inequality for the last step.

There are close antecedents in Fathi's work. When no pair is balanced,
his results~\cite[Theorems~29.4 and~30.2, \S31.4]{Fathi2026} already
force the reduced poset to have two minima. They come first in
majority order, with two additional choices after the earlier one. He
also obtains strict balance in width three with three minima or three
maxima~\cite[Corollary~30.5]{Fathi2026}. We treat the first pivot
uniformly at the weak threshold and then exclude the two additional
choices by a search that advances one majority point at a time.

\subsection{The majority order and a pivot}\label{d:pivot}

Say that \(s\) \emph{beats} \(t\) if \(\PP(s\bef t)\ge 2/3\).
Exactly one orientation of each pair wins. In a directed triangle,
the expected number of winning orientations respected by a random
extension would be at least two. Each extension respects at most two,
so each edge probability would equal \(2/3\) and the vertices would form
an antichain. Every ordering of an antichain occurs in some linear
extension (impose the ordering, which creates no cycle). There is thus
positive probability of respecting just one edge, a contradiction.
The winners give a total order extending \(P\), the \emph{majority order}.

A unique minimum lies below every other point. Deleting it preserves all
remaining comparison probabilities. For a nonchain we can therefore
reduce to at least two minima. We will show that the last minimum in
majority order has just one point before it. A second argument will
restrict the choices after that point.

For a pivot \(w\), write \(S\) for the set beating \(w\), \(h=|S|\),
and \(T\) for the points incomparable with \(w\) that it beats.
Thus \(S\) is an ideal containing the strict predecessor set \(D(w)\).
We use pivots with \(h>0\) for which every maximal point of \(S\) is
incomparable with \(w\). In particular \(S\) has at most two maximal
points. The minimal points of \(P-S\) are \(w\) and the minimal points
of \(T\), of which there are at most two.

The only correlation bound needed here is the deletion consequence
\eqref{g:delete} of Fishburn's inequality~\cite{Fishburn1984}.
Deleting another minimum cannot lower the first probability of a
given minimum. We use the dual statement for last probabilities.
After a legal prefix the suffix is uniform. Given the
prefix set, its internal order is uniform and independent of the suffix,
by concatenation.

Let \(r>0\) be the probability that \(S\) is the initial set, and \(z\)
the probability of this event followed immediately by \(w\). Call the
minimal points of \(T\) \(u,v\), with first probabilities \(d,e\) in
\(P-S\). A missing label has probability zero and all events requiring
it are empty. Then
\begin{equation}\label{d:prefix}
 z=r(1-d-e),\qquad
 \PP(u\bef w)\ge rd(1+e),\qquad
 \PP(v\bef w)\ge re(1+d).
\end{equation}
Indeed after \(S\), count a first \(u\) or the first two letters \(v,u\),
using deletion for the latter. Interchange the labels for the other bound.

In a uniform extension of \(S\), let \(R_D\) be the rank of the last
member of \(D(w)\), or zero when \(D(w)\) is empty. Put \(H=h-\EE R_D\).
In extensions starting with \(S,w\), move \(w\) into any earlier slot
after \(D(w)\). These moves are legal since \(S\) contains no successor
of \(w\). The images have total probability \(Hz\), since moving \(w\)
back recovers the original extension and its former insertion slot
is visible in the image.

\begin{lemma}\label{d:greatest}
If \(S\) has a greatest element, then \(H<2\).
\end{lemma}
\begin{proof}
Suppose \(g=\max S\) and \(H\ge2\). The insertion count gives
\(2z\le Hz\le\PP(w\bef g)\le1/3\). Put \(s=\PP(g\bef w)\ge2/3\).
On \(g\bef w\), either \(S,w\) starts the extension or a minimal
point of \(T\) precedes \(w\). With at most one such point this gives
\(s\le z+1/3\le1/2\). Otherwise, by width applied to \(g,u,v,w\),
we may name the points so that \(g<u\).

Put \(t=re>0\). When \(g\) appears before \(w\), all of \(S\) has
appeared and \(u\) has just become available. Its next probability
is at least \(d\) by deletion from \(P-S\). This counts histories
disjoint from the prefix \(S,v,u\), of mass at least \(td\).
If \(g\bef w\) and \(S\) is not the initial set, only \(v\) can
have been the first outsider before \(g\). These histories have mass
\(s-r\) and are disjoint from the histories counted for \(v\) in
\eqref{d:prefix}. Hence
\[
 d(s+t)\le1/3,\qquad s-r+t(1+d)\le1/3.
\]
We obtain \(d(2+3t)\le1\) and \(r\ge1/3+t(1+d)\).
Multiplying the latter by \(1-d\) and using
\(r(1-d)=t+z\le t+1/6\) gives \((1-2d)/6\le td^2\).
But \(0<d<1/2\) and \((1-2d)/6\ge td/2>td^2\).
\end{proof}

\subsection{Two maximal points and the first exit}\label{d:two}

Take \(w\) to be the last minimum in majority order. Thus \(h\ge1\),
every point of \(S\) is incomparable with \(w\), and \(H=h\).
Suppose \(h\ge2\). By Lemma~\ref{d:greatest}, \(S\) has two maximal
points \(X,Y\), named so that \(\PP(X\bef Y)\le1/3\).
Let \(\alpha=\PP_S(X\bef Y)\), where the subscript denotes the
uniform law on \(S\) alone. This equals the probability that \(Y\)
is last there.

Fathi's proof of Theorem~29.1~\cite{Fathi2026} also uses the matching
below, insertion slots in a stopped prefix and a final interval for
the rank of a maximal point.
Each minimum of \(T\) is above at least one of \(X,Y\), since otherwise
these three points and \(w\) form an antichain. If both \(u,v\)
exist, each of \(X,Y\) lies below at least one of them by the same
argument. These conditions give a matching on the two sides. Choose
the labels so that \(X<u\) and \(Y<v\) whenever the corresponding
label exists. With a single point, put its label on either eligible side.

If the first point outside \(S\) appears before \(S\) is complete, it
is \(w,u\), or \(v\). Write \(B,U,V\) for these events and also for
their probabilities. Thus \(r+B+U+V=1\). On \(U\), \(X\) has appeared
and \(Y\) has not, since the two together complete \(S\).
The roles reverse on \(V\). Set
\[
 \begin{array}{ll}
 C=\PP(B,\ X\bef w), & G=\PP(B,\ Y\bef w),\\
 L=\PP(U,\ w\bef Y), & M=\PP(V,\ w\bef X).
 \end{array}
\]
With \(f=1/3\), we have \(U\ge L,\ V\ge M\) and
\begin{equation}\label{d:minor}
 B-C+M=\PP(w\bef X)\le f,\qquad B-G+L=\PP(w\bef Y)\le f.
\end{equation}
On the part of \(V\) outside \(M\), the arrival of \(X\) finishes
\(S\) before \(w\). Then \(u\), if present, has just become available
with next probability at least \(d\). These histories, those from
\(U\), and those counted in \eqref{d:prefix} are disjoint. Counting on
both sides gives
\begin{equation}\label{d:exit}
 U+rd(1+e)+d(V-M)\le f,\qquad
 V+re(1+d)+e(U-L)\le f.
\end{equation}

\paragraph{Trailing points.}
Write \(k=|\ds X|\), \(j=|\ds Y|\) for the sizes of the two principal
ideals, and \(n=h-k,\ n'=h-j\), so \(n+n'\le h\).
In a uniform extension of \(S\), the probability that at least \(i\)
points follow \(X\) is at most \(\alpha^i\). Indeed, delete final
points successively. While \(X\) remains, its last probability is
at least \(1-\alpha\) by dual deletion. Thus, writing \(R_X\) for
the mean rank of \(X\) in \(S\), we have
\begin{equation}\label{d:tail}
 h-R_X\le \min\{n/2,\alpha/(1-\alpha)\}.
\end{equation}
The geometric bound follows by summing tail probabilities. For the
other bound, given the order of the other points the possible ranks
of \(X\) form a final interval starting at rank at least \(k\).

\paragraph{Early exits.}
Let \(p_i\) be the mass of prefixes of length \(h-i\) drawn from \(S\)
and containing \(X\), so \(p_0=r\). For \(1\le i\le n\), let
\(a_i,u_i\) be the masses of such prefixes followed immediately by
\(w,u\), respectively. Since \(Y\) is absent, \(v\) is unavailable.
The only other possibility is a point in \(S\). Conditional on a
larger prefix set counted by \(p_{i-1}\), the last point of that prefix
must differ from \(X\) for this transition to occur. By dual deletion
from \(S\), this has probability at most \(\alpha\). Also, deleting
the remaining points of \(S\) can only raise the first probability of
\(u\) if it is available. Therefore
\[
 p_i\le a_i+u_i+\alpha p_{i-1},\quad
 u_i\le d p_i,\quad \sum_{i=1}^n a_i=C,\quad \sum_{i=1}^n u_i=U.
\]
Summing and, separately, iterating \((1-d)p_i\le a_i+\alpha p_{i-1}\)
give
\begin{equation}\label{d:geom}
 (1-\alpha)U\le d(U+C+\alpha r),\qquad
 U\le\frac{d(\alpha r+C)}{1-d}
       \sum_{\ell=0}^{n-1}\left(\frac{\alpha}{1-d}\right)^\ell .
\end{equation}
In the iteration each \(a_i\) uses at most \(n\) terms of the sum.
Here \(d<1\) since \(w\) has positive first probability in \(P-S\).
All corresponding bounds for the other side use
\((G,V,e,1-\alpha,n')\) in place of \((C,U,d,\alpha,n)\).

\paragraph{Insertion of the minimal pivot.}
Stop just before the first point outside \(S\cup\{w\}\), or at
termination. If \(w\) occurs in this prefix, write \(I\) for the
other points of the prefix. Given \(I\) and the suffix, all orders
of \(I\) with any of the \(|I|+1\) insertion slots for \(w\) are
equally likely. The suffix, if nonempty, starts outside \(S\cup\{w\}\).
Its legality is independent of the order and slot.

The part \(I=S\) has mass \((1+h)z\), of which \(hz\) lies in \(B\).
Its contribution to \(C\) is \((h-R_X)z\), counting slots after \(X\)
but before the end. Proper sets \(I\) have total mass \(B-hz\) and
contain at most one of \(X,Y\). Write \(P_X,P_Y\) for their respective
masses containing these points. Then
\begin{equation}\label{d:insert}
 P_X+P_Y\le B-hz,\qquad \alpha(r+hz)+U+P_X\le f .
\end{equation}
Indeed \(X\bef Y\) holds on disjoint events of masses \(\alpha r\)
(the prefix set is \(S\) with \(Y\) last), \(\alpha hz\) (the
earlier insertions into such orders), \(U\), and \(P_X\).

For a proper \(I\) containing \(X\), put \(m=|I|\). The same final
interval argument gives mean rank at least \((m+k)/2\) in \(I\).
The fraction of slots placing \(X\) before \(w\), averaged over orders,
is at most
\[
 \frac{m+2-k}{2(m+1)}\le\frac{n+1}{2h}=:c_n ,
\]
since the fraction increases weakly up to \(m=h-1\). Hence
\begin{equation}\label{d:proper}
 C\le c_n P_X+\min\{n/2,\alpha/(1-\alpha)\}z .
\end{equation}
Use the analogous bound for \(G\). Since \(c_n,c_{n'}\le1/2\)
and \(n+n'\le h\), summing gives \(2(C+G)\le B\). Adding
\eqref{d:minor} now gives \(B\le4/9\).

\subsection{Linear certificates for the first pivot}\label{d:linear}

To exclude \(h\ge2\), use the nine nonnegative variables
\(r,B,z,U,V,L,M,C,G\) in this order. Homogenize using
\(1=r+B+U+V\), including in \(f=1/3\). For fixed \(d,e,\alpha\)
the following constraints are linear.

\paragraph{Common constraints.}
For \(h\ge11\), put \(h_*=11\), and otherwise put \(h_*=h\).
Use \(B\ge h_*z,\ U\ge L,\ V\ge M\), the identity for \(z\) in
\eqref{d:prefix}, both inequalities in \eqref{d:exit} and
\eqref{d:minor}, \(2(C+G)\le B\), the first bound of \eqref{d:geom}
on both sides, and \(\alpha(r+h_*z)+U\le f\) from
\eqref{d:insert}. These alone suffice for all \(h\ge11\), regardless
of \(k,j\).

\paragraph{Sizes five through ten.}
For \(1\le k<h\) use \(h-k\) as a lower bound for \(j\).
Add \eqref{d:proper} with \(P_X\le B-hz\) and the finite sum
in \eqref{d:geom}, on both sides. Increasing \(n'\) to \(k\)
weakens the bounds. Since either maximal point can be inserted
last and has at most \(h\) slots, \(1/h\le\alpha\le1-1/h\).

\paragraph{Sizes two through four.}
Use the same constraints with actual \(1\le k,j<h,\ k+j\ge h\).
In addition impose \eqref{d:insert}, substituting the respective lower
bounds \((C-nz/2)/c_n,\ (G-n'z/2)/c_{n'}\) for \(P_X,P_Y\).
When \(k+j=h\), the two principal ideals are disjoint with no cross
relations, so uniform shuffling gives \(\alpha=j/h\).
When \((h,k,j)=(3,2,2)\), symmetry gives \(\alpha=1/2\).

For \((3,2,1)\), \(S\) is a two-point chain ending at \(X\) together
with an isolated \(Y\). The three orders give \(h-R_X=1/3\) and
\(h-R_Y=1\). Thus \(G\ge z\), \(C\ge z/3\), and
\(3C\le B-2z\) by \(c_n=1/3\). Also \(M\ge zV\). Indeed, moving
\(w\) to the front in the prefix \(S,w\) shows that its original
first probability is at least \(z\). After an early \(v\), \(w\)
remains available and has next probability at least \(z\) by deletion.
Divide \(32z\) into the closed intervals \([i,i+1]\),
\(0\le i\le4\), adding both endpoint bounds and \(32M\ge iV\).
They cover the required range since \(32z\le32B/3\le128/27<5\).

\paragraph{From intervals to rows.}
Start \(d,e,\alpha\) in \([0,1]\), with the indicated restrictions
on \(\alpha\) for \(h\le10\). At an internal node bisect a longest
interval, resolving ties in the order \(d,e,\alpha\), and check both
closed halves. For a box
\([d_0,D_0]\times[e_0,E_0]\times[t,T]\), use endpoints that relax
each bound. For example, the identity in \eqref{d:prefix} and the
first inequalities of \eqref{d:exit} and \eqref{d:geom} give
\begin{align*}
 (1-D_0-E_0)r&\le z\le(1-d_0-e_0)r,\\
 U+d_0(1+e_0)r+d_0(V-M)&\le f,\\
 (1-T)U&\le D_0(U+C+Tr).
\end{align*}
Here \(V-M\ge0\) is essential. In \eqref{d:insert} take the lower
endpoint \(t\). For the terms depending on \(\alpha\) in
\eqref{d:proper} and the finite sum, take \(T\) and replace \(d\)
by \(D_0\). The resulting polynomial bounds are
\begin{align*}
 (1-T)\bigl(C-c_n(B-hz)\bigr)&\le Tz,\\
 (1-D_0)^n U&\le D_0(Tr+C)
 \sum_{\ell=0}^{n-1}T^\ell(1-D_0)^{n-1-\ell}.
\end{align*}
They remain valid at an upper endpoint of one by direct substitution.
For the opposite side use \([1-T,1-t]\) for \(1-\alpha\) and the
interval for \(e\).

\paragraph{Certificate order.}
In \texttt{verify/weights.json} the large-size root comes first,
then sizes five through ten, then sizes two through four. Within each
group vary \(h,k,j,i\) in increasing lexicographic order, using only
the applicable indices. A binary list represents the lower and upper
halves in that order. At other nodes the entries are row multipliers.
Use the common constraints in the order above, taking the lower bound
for \(z\) first. For \(h\le10\), on each side in turn, \(X\) before
\(Y\), append
the two bounds in \eqref{d:proper} in the order displayed and then
the finite sum bound. Where applicable append the second and then
the first bound of \eqref{d:insert} after substitution. For the
exceptional shape append the three extra bounds on \(G,C,3C\),
the lower and upper bounds on \(32z\), then \(32M\ge iV\).

Orient every row to be nonnegative. At each terminal box the certificate
supplies nonnegative integer weights on the rows. Adding the weighted
rows gives a strictly negative coefficient on every one of the nine
unknowns, impossible by normalization. The exact rational check in
\texttt{verify/check.py} and its replay in \texttt{verify/replay.py}
cover 54 initial boxes and \(6{,}309\) terminal boxes, comprising
433 for \(h\ge11\), \(4{,}747\) for \(5\le h\le10\), and
\(1{,}129\) for \(2\le h\le4\). In particular no box needs to be
discarded on numerical grounds. This concludes the exclusion of
\(h\ge2\).

It follows that \(h=1\). There are precisely two minima \(b,a\), with
\(a=w\), and the majority order starts \(b,a\). We next exclude
the possibility that two additional points become available after \(b\).

\subsection{The two-minimum fork}\label{d:fork}

For the analogous configuration under strict majorities,
Fathi~\cite[Theorem~31.7 and Corollaries~31.8 and~31.15]{Fathi2026}
restricts the next minimal layers. We work directly from the first
four marked points.

\begin{lemma}\label{d:forklemma}
Under the weak balance hypothesis \(\delta(P)\le1/3\), if the only
minima are \(b,a\) and the majority order starts \(b,a\), there cannot
be two distinct points \(x,y\) with \(D(x)=D(y)=\{b\}\).
\end{lemma}
\begin{proof}
Suppose there are such points, naming them so \(x\) beats \(y\).
Start with \(L=(b)\) and \(C=\min(P-L)\), listed in relative
majority order. Width gives \(C=(a,x,y)\). The third point of the
full majority order need not be specified.

At every node, \(L\) is an initial segment of the majority order,
\(C\) is the ordered list of minimal points of \(P-L\), and the
full predecessor sets on the marked ideal \(D=L\cup C\) are known.
We identify lists with their sets when taking unions or deleting
points. Reading the two lists consecutively gives the restriction of
the majority order to \(D\), even though unmarked points can
intervene after \(L\) in the full majority order. The tree uses the
following three operations.

\paragraph{Advance one point.}
The first majority point outside \(L\) is the first point \(g\) of \(C\).
Append \(g\) to \(L\). The retained points \(C-\{g\}\) stay minimal.
Enumerate each possible number of newly minimal points from zero up
to the remaining capacity in a list of size three. Label the new points
in relative majority order. For each, enumerate every ideal of the
enlarged \(L\) containing \(g\) as its predecessor set. This is
necessary because the point was unavailable before removing \(g\)
and is available now. Interleave new and retained lists in every way
preserving their two orders. Thus every legal continuation occurs.
Advances are used only when \(C\) has two or three points, so the
new list is nonempty.

\paragraph{Use a greatest element.}
Suppose \(|C|=3\), with first point \(g\), and \(D(g)=L\).
Suppose for each \(s\in C-\{g\}\) there is \(r\in L\) with
\(D(s)\subseteq D(r)\). Take \(s\) to be the earlier of these two
points and let \(S\) be the full majority segment preceding it.
Each point of \(S-L\) is incomparable with both remaining points
of \(C-\{g\}\), since both are later and all their predecessors
belong to \(L\). Width forces \(S-L\) to be a chain. Its least point
is \(g\), above all of \(L\), so \(S\) has a greatest element.
In every extension of \(S\), both \(r\) and \(g\) occur after
all of \(D(s)\). Thus \(H\ge2\) for the pivot \(s\), contradicting
Lemma~\ref{d:greatest}.

\paragraph{Apply a quadratic certificate.}
We use the first-exit decomposition of specified-prefix
probabilities~\cite[Lemma~30.1]{Fathi2026}. For each ideal \(I\)
of \(D\) use \(I+j=I\cup\{j\}\) and put
\[
 F_I=\frac{e(P-I)}{e(P)},\qquad
 E_I=F_I-\sum_{j\in\min(D-I)}F_{I+j}.
\]
Here \(F_I\) is the probability of any fixed legal ordering of \(I\)
as prefix. The variable \(E_I\) is its mass followed by a point
outside \(D\), counting termination as outside when \(I=D=P\).
In particular the probability of exiting just after the set \(I\)
in any internal order is \(e(I)E_I\).
Each exterior point lies above some member of \(C\), so \(E_I=0\)
if \(I\cap C=\varnothing\). Also set \(E_I=0\) if some ideal
\(J\supseteq I\) of \(D\) has three available marked choices.
Any exterior point available after \(I\) would remain available
after \(J\), contradicting width. Neither rule removes \(E_D\).
Call the ideals surviving both tests active.
By backward substitution each \(F_I\) is linear in the remaining
variables \(E_I\). Write \(N=F_\varnothing=1\).

For distinct available marked choices \(j,k\) at \(I\), and for any
available marked choice \(j\) in the second bound, deletion gives
\begin{equation}\label{d:fish}
 F_I F_{I+j+k}\ge F_{I+j}F_{I+k},
 \qquad F_I E_{I+j}\ge E_I F_{I+j}.
\end{equation}
For the second inequality sum over the currently available exterior
choices, all of which stay available after \(j\). Further choices
only increase the exit probability.

For every incomparable marked pair \(s,t\) with \(s\) beating \(t\),
count minority histories in which \(t\) appears before the first
exterior point. This gives
\[
 A_{st}=\sum_{\substack{I:\ s\notin I\\ t\in\min(D-I)}} e(I)F_{I+t},
 \qquad R_{st}=N-3A_{st}\ge0 .
\]
Let \(\mathcal J\) collect the remaining possible exit ideals \(I\)
missing both \(s,t\) with \(D(t)\subseteq I\cup D(s)\).
Take \(\mathcal K=\mathcal J\) when nonempty and also each singleton
subfamily of \(\mathcal J\). Then
\begin{equation}\label{d:wait}
 H'=D(s)\cup\bigcap_{I\in\mathcal K} I,\qquad
 R_{st}F_{H'}\ \ge\ 3F_{H'+t}\sum_{I\in\mathcal K} e(I)E_I .
\end{equation}
Indeed, after the exterior step wait until all predecessors of \(s\)
have appeared, stopping immediately if already present. If \(t\)
has appeared then it preceded \(s\). Otherwise \(s\) is still absent,
\(t\) is available and the deleted set contains \(H'\). Since
\(D(t)\subseteq H'\), the next probability of \(t\) is at least
\(F_{H'+t}/F_{H'}\) by deletion. This applies to every stopped history
by uniformity of its suffix. The histories from these exits are disjoint
from those contributing to \(A_{st}\), proving \eqref{d:wait}.

\paragraph{Verification.}
At each quadratic leaf the rows are \eqref{d:fish}, \eqref{d:wait}
and the nonnegative products \(R_{st}R_{ij}\) and \(R_{st}E_I\).
The supplied nonnegative integer combination has all coefficients
nonpositive after collecting like monomials, with a strictly negative
coefficient of \(E_D^2\). This is impossible since \(E_I\ge0\)
and \(E_D=F_D=e(P-D)/e(P)>0\).
The tree in \texttt{verify/adaptive\_weights.json} specifies every
operation. The exact checks generate every required child, check the
greatest-element hypotheses, and evaluate the quadratic combinations.
There are 55 advances, 10 applications of Lemma~\ref{d:greatest}
and 354 quadratic leaves. This exhausts the fork.
\end{proof}

\paragraph{Reading the tree.}
The letter \texttt{G} denotes a greatest-element case, an
\texttt{advance} list gives all children, and a polynomial leaf
lists zero-based row indices paired with weights. Use the same
advance order and depth-first ideal order as in the gold tree,
starting with the insertion order \(b,a,x,y\).
For incomparable pairs in lexicographic order of positions in
\(LC\), record \(R_{st}\) and append \eqref{d:wait} first for
the full eligible family when nonempty, then for each singleton
in ideal order if the family has size at least two. Next, for
each ideal, append the first bound in \eqref{d:fish} for each
unordered pair of available choices in insertion order, then,
if the ideal is active, the second bound for each choice in that
order. Finally list the \(R_{st}\)'s followed by the active \(E_I\)'s
and append products for index pairs \(i\le j\) in lexicographic
order with the first factor an \(R_{st}\).

\begin{proof}[Proof of Theorem~\ref{d:main}]
Suppose \(\delta(P)<1/3\). After deleting unique minima as above,
the majority order begins with the two minima \(b,a\). Write
\([v]\) for the probability of starting with a word \(v\).
Then \([b]=\PP(b\bef a)>2/3\), whereas
\([ba]=[ab]\le[a]<1/3\), by exchanging the first two points.
By Lemma~\ref{d:forklemma}, after \(b\) there is at most one
alternative \(x\) to \(a\). If it exists then
\([bx]\le\PP(x\bef a)<1/3\), since \(a\) beats \(x\).
In either case \([b]<2/3\), a contradiction.
\end{proof}

\section{Equality and the three-point block}\label{e:equality}

Let \(E\) be the three-point order consisting of \(b<x\) and an isolated
point \(a\). In an ordinal sum, every point of an earlier summand is below
every point of each later summand. We extend the width-two classification
of Aigner~\cite{Aigner1985}, also discussed by Sah~\cite{Sah2021}.

\begin{theorem}\label{e:main}
For a finite poset \(P\) of width at most three, \(\delta(P)\le1/3\)
if and only if \(P\) is an ordinal sum of singletons and copies of \(E\).
In particular every finite poset of width exactly three has
\(\delta(P)>1/3\).
\end{theorem}

\begin{proof}
Assume \(\delta(P)\le1/3\) and induct on the number of points, allowing
the empty sum. A unique minimum splits off as a singleton, with no change
to probabilities on the rest. Otherwise, for nonempty \(P\), the
weak inequalities used throughout Sections~\ref{d:two}
and~\ref{d:linear} show that there are two minima and the majority order
starts with them, say \(b,a\).

\paragraph{Three equally likely beginnings.}
By Lemma~\ref{d:forklemma}, after \(b\) there is at most one choice
besides \(a\). Since \([b]\ge2/3\) and \([ba]=[ab]\le[a]\le1/3\),
there is exactly one, say \(x\). We have \(D(x)=\{b\}\).
As \(a\) beats \(x\),
\[
 2/3\le[b]=[ba]+[bx]\le[a]+\PP(x\bef a)\le 1/3+1/3.
\]
Thus \([ab]=[ba]=[bx]=1/3\) and \([a]=[ab]\).
Every legal prefix has positive probability. Consequently \(b\)
is the unique minimum after deleting \(a\) and is below every point
other than \(a,b\).

The majority order begins \(b,a,x\). Indeed, each remaining point
\(y\) lies above \(x\) or \(a\), the minima after deleting \(b\).
If \(a<y\), then \(y\bef x\) can occur only on the starts \(ab,ba\),
and the legal prefix \(bax\) has positive probability. Thus
\(\PP(y\bef x)<2/3\), so \(x\) beats \(y\). If \(x<y\) this
conclusion is automatic.

\paragraph{Splitting off a block.}
Put \(R=P-\{b,a,x\}\), \(M=e(R)\). Equal prefix probabilities give
\[
 e(P-\{b,a\})=e(P-\{b,x\})\ge M .
\]
On the left, choosing \(x\) next accounts for \(M\) extensions.
The excess is positive precisely when some point has predecessor
set \(\{b,a\}\). On the right the analogous choice is \(a\), and
the excess is positive precisely when some point has predecessor
set \(\{b,x\}\). Indeed each minimum of \(R\) has predecessor set
one of
\[
 \{b,a\},\qquad \{b,x\},\qquad \{b,a,x\},
\]
since it lies above \(b\) and at least one of \(a,x\).
If both counts equal \(M\), all minima of \(R\) lie above the
three-point block and \(P=E\oplus R\).

\paragraph{Excluding positive excess.}
Otherwise both of the first two predecessor types occur.
List the minima of \(R\) in relative majority order, recording their
types. Width permits two or three entries. There are two words of
length two and \(3^3-2\cdot2^3+1=12\) of length three containing both
required types. For each of these 14 roots start the tree procedure
of Section~\ref{d:fork} with \(L=(b,a,x)\) and \(C=\min R\).
Here \(L\) is a majority initial segment and every exterior point is
above a member of \(C\). Thus the support rules, the enumeration of
advances and the inequalities \eqref{d:fish} and \eqref{d:wait}
apply unchanged. No equality of prefix probabilities is needed in
the trees themselves.

The certificates in \texttt{equality/weights.json} give 81 quadratic
leaves, 11 advances and two applications of Lemma~\ref{d:greatest}.
Use the tree ordering of Section~\ref{d:fork}, inserting labels
\(b,a,x\) followed by \(u,v\) or \(u,v,q\), with the shorter
lists first and words lexicographic in the displayed type order.
The driver \texttt{equality/check.py} enumerates the roots both by
filtering words and by permuting the required pair with an optional
third entry. The two checks use the same data. One collects coefficients
directly. The other evaluates each quadratic at unit vectors and
their pairwise sums, recovering the mixed coefficients by subtraction.
All roots are excluded, so \(P=E\oplus R\).

Linear extensions of an ordinal sum concatenate independently, hence
the probabilities within \(R\) are unchanged and induction applies.
Conversely, \(E\) has three extensions, splitting each incomparable
pair one against two. Comparisons between blocks are forced.
Thus a sum containing \(E\) has balance \(1/3\), and a sum of
singletons has balance zero. Every such sum has width at most two.
\end{proof}

The strict inequality for width three is pointwise. The argument gives
no uniform positive gap above one third. In each nonchain attaining
equality, the two comparisons from the example in Section~\ref{intro}
can be made inside any one copy of \(E\). Every local extension has
the same number of completions outside that block, so the same two
comparisons give a gold partition of the entire order.

\Needspace{16\baselineskip}
\subsection{An example of width exactly three}\label{example}
Olson and Sagan~\cite[\S6]{OlsonSagan2018} discuss the value
\(14/39\) for small posets of width greater than two. A smaller
value is attained by the ten-point example \(W_{10}\) recorded in
the \texttt{wustep/maths} project~\cite{W10}. Take the transitive
closure of the following covers, with the first entry below the second.
\[
\begin{array}{llllll}
(0,2)&(0,3)&(1,4)&(2,4)&(1,5)&(3,5)\\
(4,6)&(6,7)&(3,8)&(6,8)&(5,9)&(7,9)
\end{array}
\]
The chains \((0,2,4,6,7,9)\), \((3,5)\) and \((1,8)\) cover the
order, and \(\{1,2,3\}\) is an antichain. Of the
\(10!/(6!\,2!\,2!)=1{,}260\) shuffles preserving these chains,
187 obey all the covers. The smaller counts for incomparable pairs,
grouped by first label and ordered by increasing second label, are
\[
\begin{array}{c|rrrrrrrr}
\text{first label}&0&1&2&3&4&5&7&8\\ \hline
\text{smaller counts}&53&64,45&65,9&66,33&33,65&66,9,45&64&53
\end{array}
\]
Thus \(\delta(W_{10})=66/187=6/17\). A gold partition uses the
questions \(3\bef4\) and \(2\bef3\). The counts with answers
ordered no, yes along both axes are
\[
 \begin{pmatrix}0&66\\65&56\end{pmatrix}.
\]
The row totals plus their largest entries are 132 and 186.
This calculation bounds any universal width-three improvement over
one third by \(6/17-1/3=1/51\).

\section{Verification and reproducibility}\label{verification}
The mathematical reductions specify necessary inequalities for an
obstruction. Numerical search can suggest how to combine them, but a
certificate proves the required contradiction by exact arithmetic.
In particular, feasibility tolerances play no role. The following
table identifies the certificates relative to the verification archive.

\begin{center}
\small
\begin{tabular}{@{}llr@{}}
\toprule
Part of proof & Certificate & Weighted leaves\\
\midrule
Gold, longer starts & \texttt{related/gold/gold\_weights.json} & 24\\
Gold, fork & \texttt{related/gold/fork\_weights.json} & 417\\
Direct, linear & \texttt{verify/weights.json} & 6,309\\
Direct, fork & \texttt{verify/adaptive\_weights.json} & 354\\
Equality & \texttt{equality/weights.json} & 81\\
\bottomrule
\end{tabular}
\end{center}
The counts exclude the 183 gold census leaves and the twelve
greatest-element leaves in the direct and equality trees. The case
trees in the files direct the order of verification. The programs
generate the required branches from the mathematical rules and
demand a certificate or a valid exclusion for every branch.

\paragraph{Reproduction.}
Download \texttt{width-three-v1.0.0.zip} from the
\href{https://github.com/long-mathematics/sorting-theory/releases/tag/width-three-v1.0.0}{versioned verification archive}
\cite{Archive}. Extract it and run the following command in the
extracted directory on a system with a POSIX shell, \texttt{sha256sum},
\texttt{diff} and Python 3.11 or later.
\begin{verbatim}
sh reproduce-width-three.sh
\end{verbatim}
The script checks the file digests, runs both implementations for
each group above, reproduces Section~\ref{example}, and compares
the output with \texttt{width-three-verified.txt}. Python uses only
its standard library. An alternative to the shell driver is to run
each of the following commands in order.
\begin{verbatim}
python3 -I -S -B equality/check.py
python3 -I -S -B related/gold/check.py
python3 -I -S -B related/gold/replay.py
python3 -I -S -B related/w10.py
\end{verbatim}
The first command includes the direct proof. The second and third
each regenerate the delayed-pivot censuses. Keep assertions enabled.

\paragraph{Additional checks.}
Running \texttt{sh reproduce-width-three.sh --audit} also requires
a C++17 compiler supporting 128-bit integers. The tests reconstruct
the initial parameter boxes, enumerate children by a separate method,
compare the five sets of surviving words and check that deleting a
required branch is detected. They also test the counting arguments on
small orders. Among \(2{,}902{,}130\) naturally labelled orders of
sizes two through eight, \(704{,}566\) have width at most three.
We tested event counts in \(9{,}243{,}733\) greatest-element cases
and \(7{,}805{,}814\) oriented two-maximum cases. The waiting bound
was checked in \(3{,}255{,}110\) instances on three through six
points. In \(731{,}359\) seven-point checks of the first inequality
of \eqref{g:cutoffeq}, equality occurred \(57{,}227\) times.
This illustrates the need for the weak inequality before applying
the strict lower bound. Natural labellings can include isomorphic
copies. None of these finite samples is used to extrapolate to
arbitrary size.

\paragraph{Scope of verification.}
The two implementations consume the same weights and implement the
same mathematical reductions. Agreement tests the encodings and
arithmetic. The proofs that the inequalities apply to arbitrary
posets, that the cases are exhaustive, and that the programs implement
those arguments remain subject to mathematical review. There is no
proof-assistant formalization.

\section*{Contribution and use of artificial intelligence}
Christopher D. Long selected the problems, directed the investigation
and requested the audits and publication. OpenAI Codex developed
the mathematical arguments, wrote the verification programs, prepared
and checked the certificates, searched the literature and drafted
the manuscript. The text is primarily AI-generated. The internal
reviews were performed by AI systems. The contributor reports that
no part of the mathematical contribution has been checked and understood
by a human at submission. The exact computations and the AI reviews
do not constitute human peer review.

\clearpage
\begingroup
\normalsize
\newcommand{\refdoi}[1]{\href{https://doi.org/#1}{\nolinkurl{doi:#1}}}
\newcommand{\refarxiv}[1]{\href{https://arxiv.org/abs/#1}{\nolinkurl{arXiv:#1}}}

\endgroup

\end{document}